\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The quantum capacity of the symmetric platypus channel},pdfauthor={John Tripodo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\N}{\mathcal N}
\newcommand{\E}{\mathsf E}

\title{The quantum capacity of the\\symmetric platypus channel}
\author{John Tripodo}
\date{Preprint $\cdot$ 12 December 2026}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
The symmetric platypus is a qutrit channel whose one-use coherent information is known, but whose regularized coherent information is not determined by the one-use calculation. We prove that the maximum coherent information of $n$ copies used jointly is $n\log_2\ph$, where $\ph=(1+\sqrt5)/2$. The converse applies to every joint input, and a product input attains the bound. The proof controls the entropy lost when one qubit is measured. That estimate can be iterated and inserted into a trace inequality that bounds the optimization over all erasure sectors at once.
\end{abstract}

\section{Channel and result}
The sender and receiver are qutrits and the environment is a qubit. The symmetric platypus is defined by the isometry
\begin{equation}\label{eq:isometry}
 V\ket{0}=\frac{\ket{00}+\ket{11}}{\sqrt2},\qquad
 V\ket{1}=\ket{20},\qquad V\ket{2}=\ket{21}.
\end{equation}
The receiver is the first factor on the right. Set
$\N(\rho)=\tr_E(V\rho V^\dagger)$ and
$\N^c(\rho)=\tr_B(V\rho V^\dagger)$.
Write $S(\rho)=-\tr\rho\log\rho$ in nats, with $0\log0=0$, and let $q_n$ be the maximum of
$S(\N^{\otimes n}(\rho))-S((\N^c)^{\otimes n}(\rho))$ over all density matrices on the $n$ input qutrits.

\begin{theorem}\label{thm:main}
For every integer $n\geq1$, $q_n=n\log\ph$. One maximizing input is $\rho_*^{\otimes n}$, where
\[
 \rho_*=(1-u)\ket{0}\bra{0}+u\ket{1}\bra{1},
 \qquad u=1/\sqrt5.
\]
Consequently the unassisted quantum capacity is $\log_2\ph$ qubits per channel use.
\end{theorem}

This is the $s=1/2$ member of the family introduced by Leditzky, Leung, Siddhu, Smith and Smolin \cite[Sec.~III-A, Eq.~(20)]{platypus}. Their one-use calculation, reduction to an entropy minimization over erasure sectors, and two-use symmetric result appear in Sections IV-A, V and VI-B of that paper. The exact all-use question for \eqref{eq:isometry} is recorded as problem \texttt{op\_dfb4aa012543d43a} in the QIQCOP Zoo \cite{zoo}. Related approaches to spin alignment include \cite{alhejji}; Song and Chen's counterexample to a stronger majorization statement \cite{song} does not refute the entropy inequality in the original question. Smith and Wu obtain additivity for other nondegradable channel families \cite[Sec.~V]{smithwu}. Here we address repeated uses of this fixed symmetric channel, without an assisting channel. We do not require entropy minimization for each prescribed distribution of sector weights.

The proof has three parts. First, a binary hypothesis-testing curve bounds the entropy increase under a two-way mixture. Second, measuring one qubit gives a loss in entropy that can be charged to that qubit without using up the bounds for the others. Finally, a scalar interpolation converts this budget into a trace inequality for the full coherent-information optimization.

\section{Binary mixtures}\label{sec:binary}
Let $h(p)=-p\log p-(1-p)\log(1-p)$, and define
\begin{equation}\label{eq:cost}
 f(x)=h\!\left(\frac{1-\sqrt{1-4x^2}}{2}\right),\qquad 0\leq x\leq\tfrac12 .
\end{equation}
This function is increasing and convex. Indeed, with $z=\sqrt{1-4x^2}$,
\[
 f'(x)=4x\frac{\operatorname{artanh}z}{z},\qquad
 f''(x)=4\frac{\operatorname{artanh}z-z}{z^3}
\]
in the open interval; continuity gives the endpoint claims.

\begin{lemma}[Binary entropy comparison]\label{lem:binary}
For positive definite density matrices $A,B$, set
\[
 J(A,B)=S((A+B)/2)-\tfrac12(S(A)+S(B)),\qquad
 T=\exp\!\left(\tfrac12(\log A+\log B)\right).
\]
Then $0\leq\tr T\leq1$ and
\begin{equation}\label{eq:binary}
 J(A,B)+f(\tfrac12\tr T)\leq\log2.
\end{equation}
\end{lemma}
\begin{proof}
For positive definite $X,Y$, not necessarily of equal trace, write
\[
 C_t(X,Y)=\tr(X-tY)_+-\mathbf1_{t<1}\tr(X-tY),\qquad
 D_0(X\Vert Y)=\tr X(\log X-\log Y)-\tr X+\tr Y.
\]
The positive part $M_+$ retains the positive eigenvalues of $M$ and replaces all others by zero. The testing representation of relative entropy is
\begin{equation}\label{eq:frenkel}
 D_0(X\Vert Y)=\int_0^\infty C_t(X,Y)\frac{\dd t}{t},\qquad
 D_0(Y\Vert X)=\int_0^\infty C_t(X,Y)\frac{\dd t}{t^2}.
\end{equation}
For the first identity, apply Frenkel's Theorem 6 \cite{frenkel}, in its trace-corrected form, to the pencil $(1-s)X+sY$. Substitute $t=-s/(1-s)$ on $s<0$ and $s>1$; the pencil is positive on $0\leq s\leq1$. On the first interval the negative trace is $(1-s)(\tr(X-tY)_+-\tr(X-tY))$; on the second it is $(s-1)\tr(X-tY)_+$. In both cases the transformed weight is $\dd t/t$. The second identity follows by inversion and $C_{1/t}(Y,X)=C_t(X,Y)/t$ for $t\ne1$. The testing representation also fits the framework of Hirche and Tomamichel \cite{hirche}. The trace terms in \eqref{eq:frenkel} are essential because the intermediate $T$ below is not normalized.

Let $F(t)=\tr(A-tB)_+$. The variational formula $\tr M_+=\max_{0\leq P\leq\id}\tr PM$ makes $F$ convex. Positive definiteness gives $F(t)=1-t$ near zero and $F(t)=0$ for large $t$. Its distributional second derivative is therefore a probability measure $\mu$ on a compact subinterval of $(0,\infty)$, and
\[
 F(t)=\int(r-t)_+\dd\mu(r),\qquad \int r\dd\mu(r)=1.
\]
The second assertion follows by setting $t=0$. Thus $\dd P=r\dd\mu$ and $\dd Q=\dd\mu$ are two classical probability measures with exactly the same binary testing curve.

For clarity, matching this curve also matches both midpoint entropies. For $0<t<2$,
\[
 \tr\bigl(A-t(A+B)/2\bigr)_+=(1-t/2)F\!\left(\frac{t}{2-t}\right);
\]
for $t\geq2$ the positive part is zero. For the reverse pair the analogous formula uses $tF(1/t)+1-t$ as its original testing curve. These identities also hold for $P,Q$. Applying \eqref{eq:frenkel} to the midpoint in both directions shows that $J(A,B)$ equals the classical Jensen--Shannon divergence of $P,Q$. This use of the curve does not require a quantum measurement that is optimal at every threshold.

Put $b=\int\sqrt r\dd\mu(r)$. By Cauchy--Schwarz, $b\leq1$. The scalar second-order remainder of $(1+r)/2-\sqrt r$ about $r=1$, whose curvature is $1/(4r^{3/2})$, gives
\begin{equation}\label{eq:defect}
 1-b=\int_0^\infty\frac{C_t(A,B)}{4t^{3/2}}\dd t .
\end{equation}
More explicitly, this scalar remainder is the integral of $(r-t)_+-\mathbf1_{t<1}(r-t)$ against that curvature, and integration against $\mu$ gives \eqref{eq:defect}. For any positive definite $W$, splitting
$A-s^2B=(A-sW)+s(W-sB)$ and cancelling the trace corrections gives
$C_{s^2}(A,B)\leq C_s(A,W)+sC_s(W,B)$. Substitute $t=s^2$ in \eqref{eq:defect}. The two terms integrate with weights $1/(2s^2)$ and $1/(2s)$, respectively, so
\[
 1-b\leq\tfrac12\bigl(D_0(W\Vert A)+D_0(W\Vert B)\bigr).
\]
Taking $W=T$ cancels the logarithmic terms and gives the right side $1-\tr T$. Thus $\tr T\leq b$.

Under the mixture measure $(P+Q)/2$, the posterior for $P$ is $p=r/(1+r)$. The classical Jensen--Shannon divergence is $\log2-\mathbb E h(p)$, and
$\mathbb E\sqrt{p(1-p)}=b/2$. Since $h(p)=f(\sqrt{p(1-p)})$, Jensen's inequality and monotonicity of $f$ yield \eqref{eq:binary}.
\end{proof}

\section{An entropy budget for many qubits}\label{sec:budget}
For a qubit site $i$ let $\E_i=\frac12\tr_i$ denote the normalized partial trace, taking operators on all sites to operators on the remaining sites. It sends the identity to the identity. For a full-rank state $\rho$ set
\[
 G_i(\rho)=\tr\exp(\E_i\log\rho).
\]
The trace is on the remaining sites. The finite-dimensional Gibbs variational principle gives
\begin{equation}\label{eq:gibbs-site}
 \min_\omega D_0((\id_i/2)\otimes\omega\Vert\rho)
 =-\log2-\log G_i(\rho),
\end{equation}
where $\omega$ is a density matrix on the remaining sites. To see this, expand the relative entropy: its value is $-\log2-S(\omega)-\tr\omega\E_i\log\rho$. For Hermitian $K$, the maximum of $S(\omega)+\tr\omega K$ is $\log\tr e^K$, attained by $e^K/\tr e^K$, by nonnegativity of $D_0(\omega\Vert e^K/\tr e^K)$. This also shows $0<G_i(\rho)\leq1/2$. For positive semidefinite $X$ the same entropy expressions use $0\log0=0$, as follows by a positive definite approximation. We use below that $H\mapsto\tr e^H$ is convex, which follows from its unnormalized variational expression as the supremum over $X\geq0$ of $\tr XH-\tr X\log X+\tr X$.

\begin{lemma}[Entropy budget]\label{lem:budget}
Every positive definite $n$-qubit density matrix satisfies
\begin{equation}\label{eq:budget}
 S(\rho)\geq\sum_{i=1}^n f(G_i(\rho)).
\end{equation}
\end{lemma}
\begin{proof}
Choose a site $i$ and a basis in which its reduced state has equal diagonal entries. For example, diagonalize that state and take the two equal-weight sum and difference of the eigenvectors. Let $U$ be the Pauli sign in this basis, $W$ the Pauli exchange, and
$\Phi_i(\rho)=(\rho+U\rho U)/2$. In this basis $\Phi_i(\rho)$ has diagonal blocks $\rho_0/2,\rho_1/2$, with $\rho_0,\rho_1$ normalized and positive definite. Set
$\Delta=S(\rho)-\frac12(S(\rho_0)+S(\rho_1))$.

\paragraph{The measured site.}
Apply Lemma~\ref{lem:binary} to $\rho,U\rho U$. With $L=(\log\rho+U\log\rho U)/2$, block entropy gives
$J(\rho,U\rho U)=\log2-\Delta$. The operator $L$ is block diagonal, and $(L+WLW)/2=\id_i\otimes\E_i\log\rho$. Convexity and unitary invariance of the trace exponential imply
\[
 \tr e^L\geq\tr e^{(L+WLW)/2}=2G_i(\rho).
\]
Together with \eqref{eq:binary} this shows $\Delta\geq f(G_i(\rho))$.

\paragraph{The other sites.}
For $j\ne i$, the pinch leaves the family $(\id_j/2)\otimes\omega$ invariant as a set of feasible forms: it sends each member to another member. Data processing under this pinch gives
\[
 \min_\omega D_0((\id_j/2)\otimes\omega\Vert\Phi_i(\rho))
 \leq\min_\omega D_0((\id_j/2)\otimes\omega\Vert\rho).
\]
Here one can use data processing \cite{frenkel,muller}; for this pinch it follows directly from convexity and unitary invariance of $\tr M_+$ in \eqref{eq:frenkel}, since the traces are unchanged. The minimizing Gibbs state in \eqref{eq:gibbs-site} is positive definite, so no singular logarithm is needed for this argument. Equation \eqref{eq:gibbs-site} now gives $G_j(\rho)\leq G_j(\Phi_i(\rho))$. On each measured block, $\log(\rho_b/2)=\log\rho_b-(\log2)\id$. Since $\E_j$ is unital, the corresponding exponential block is $\tfrac12\exp(\E_j\log\rho_b)$. Therefore
\[
 G_j(\rho)\leq G_j(\Phi_i(\rho))
       =\tfrac12\bigl(G_j(\rho_0)+G_j(\rho_1)\bigr).
\]

Apply the induction hypothesis to the two states on the remaining $n-1$ sites. Monotonicity and convexity of $f$ give
$\frac12(S(\rho_0)+S(\rho_1))\geq\sum_{j\ne i}f(G_j(\rho))$. Adding the measured-site bound proves \eqref{eq:budget}. The induction starts with the one-dimensional state on zero qubits. Conditioning on one qubit to iterate an entropy bound also appears in a different optimization setting in \cite{beigi}.
\end{proof}

\section{A trace bound for all erasure sectors}\label{sec:trace}
For $S\subseteq[n]$ and a Hermitian $H$ on $n$ qubits, let
$H_S=(\prod_{i\notin S}\E_i)H$ be the conditional expectation onto the sites in $S$. It is scalar if $S$ is empty. All partial traces below retain the original order of the surviving sites.

\begin{lemma}[Erasure-sector trace inequality]\label{lem:trace}
For every Hermitian $H$ on $n$ qubits,
\begin{equation}\label{eq:tracebound}
 \sum_{S\subseteq[n]}2^{n-|S|}\exp\bigl(\lambda_{\max}(H_S)\bigr)
 \leq \ph^n\tr e^H .
\end{equation}
\end{lemma}
\begin{proof}
We interpolate between $\tr e^H$ and the sum on the left. Set
$a=\log\ph$, $z_0=\tanh a=1/\sqrt5$, and for $0<t<1$ define
\[
 r=1-t,\qquad y=a/r,\qquad z=\tanh y,\qquad
 g=(2\cosh y)^{-1},\qquad L=g^{-r},\qquad
 w=L(z/z_0-1).
\]
Here $w\geq0$. Let $D=L+w=Lz/z_0$ and $c=D'/D$, where primes now denote derivatives in $t$. If $s=f(g)$, then
$s=\log(2\cosh y)-y\tanh y$. Hence
\[
 (\log L)'=-s,\qquad
 c=-s+\frac{y(1-z^2)}{rz},\qquad
 K:=w'-cw=L(c+s).
\]
The first two equalities follow by differentiating $r\log(2\cosh y)$ and $\log(Lz/z_0)$; the third follows from $w=D-L$. Using $f'(g)=4gy/z$ and $1-z^2=4g^2$ gives
\[
 K=\frac{f'(g)}{rg^{r-1}},\qquad K g^r-f(g)=c.
\]
Because $f$ is increasing and convex and $1/r\geq1$, the map
$u\mapsto f(u^{1/r})$ is convex on $[0,(1/2)^r]$. Its tangent at $u=g^r$ therefore gives
\begin{equation}\label{eq:tangent}
 Kx^r-f(x)\leq c\qquad(0\leq x\leq1/2).
\end{equation}

For a subset $S$, write
\[
 T_S=(\tr e^{H_S/r})^r,\qquad
 \sigma_S=\frac{e^{H_S/r}}{\tr e^{H_S/r}},\qquad
 F(t)=\sum_{S\subseteq[n]}w^{n-|S|}T_S .
\]
All traces in these definitions are on $S$. Differentiating the finite sum of exponentials of the fixed eigenvalues of $H_S$ gives $(\log T_S)'=-S(\sigma_S)$. Also, for $i\in S$, the unitality of $\E_i$ and the definition of $H_S$ imply
\[
 \E_i\log\sigma_S=H_{S\setminus\{i\}}/r-\log(\tr e^{H_S/r})\id,
 \qquad T_{S\setminus\{i\}}=T_S G_i(\sigma_S)^r .
\]
To differentiate the weights, mark one missing site $i\notin S$ and replace $S$ by $S\cup\{i\}$. The marked site is then one of the sites in the new subset. This gives
\[
 F'=\sum_{S\subseteq[n]} w^{n-|S|}T_S
 \left[-S(\sigma_S)+w'\sum_{i\in S}G_i(\sigma_S)^r\right].
\]
Similarly split $ncF$ into the contributions where a marked site is in $S$ and where it is missing, reindexing the latter in the same way:
\[
 ncF=\sum_{S\subseteq[n]} w^{n-|S|}T_S
 \left[|S|c+cw\sum_{i\in S}G_i(\sigma_S)^r\right].
\]
Subtract. The entropy budget \eqref{eq:budget}, applied to $\sigma_S$, and the tangent estimate \eqref{eq:tangent} show each bracket in $F'-ncF$ is nonpositive. Thus $F/D^n$ is nonincreasing.

At $t=0$, $w=0$, $D=2\cosh a$, and $F=\tr e^H$. At $t\uparrow1$, $L\to e^a=\ph$ and $w\to\ph(\sqrt5-1)=2$. If $d_S=2^{|S|}$ and $\lambda_S=\lambda_{\max}(H_S)$, then
\[
 e^{\lambda_S}\leq T_S\leq d_S^r e^{\lambda_S},
\]
so $T_S\to e^{\lambda_S}$. The inequality also holds for $d_S=1$. Recalling
$(\ph+2)/(2\cosh a)=(\ph+2)/(\ph+\ph^{-1})=\ph$, the endpoint comparison yields \eqref{eq:tracebound}.
\end{proof}

\section{Coherent information and the optimizer}\label{sec:capacity}
We now apply the trace bound to the actual channel \eqref{eq:isometry}. On each input, pinch between $\operatorname{span}\{\ket0\}$ and $\operatorname{span}\{\ket1,\ket2\}$. Under $V$ the two subspaces go to orthogonal receiver sectors (receiver levels $0,1$ versus level $2$). Thus off-diagonal blocks disappear upon tracing out the receiver, and input pinching leaves the environment output unchanged. On the receiver, the input pinch induces a receiver pinch. Such a pinch is an average of unitary conjugations, so it cannot lower receiver entropy. The same statements hold for the product of the local pinches; it follows that optimizing over the pinched inputs is sufficient for the converse. This is the erasure-sector reduction of \cite[Sec.~V]{platypus}.

Write $p_S$ for the weight of the sector with active sites $S$, those in the input span of $\ket1,\ket2$. Its density state $\omega_S$ is arbitrary on those sites, including entangled states. Under $V$, the active sites send $\omega_S$ to the environment and a fixed level $2$ to the receiver. The inactive sites send $\id/2$ to each marginal. Consequently the receiver entropy and the environment density matrix are respectively
\begin{equation}\label{eq:sectors}
 H(p)+\sum_S p_S(n-|S|)\log2,qquad
 \eta=\sum_S p_S\,\omega_S\otimes(\id/2)^{\otimes S^c},
\end{equation}
with factors placed at their indexed sites. The symbol $H(p)$ is the Shannon entropy of the sector weights, in nats.

Gibbs duality gives $-S(\eta)=\sup_H[\tr\eta H-\log\tr e^H]$. For singular $\eta$ the upper bound still follows from nonnegativity of the relative entropy to $e^H/\tr e^H$. To approach equality, use
$H_\varepsilon=\log((1-\varepsilon)\eta+\varepsilon\id/d)$, where $d$ is the environment dimension. Then $\tr e^{H_\varepsilon}=1$, and the logarithm converges on the support of $\eta$, with zero eigenvalues contributing no terms to its weighted trace.

For each fixed Hermitian $H$, substituting the expression for $\eta$ from \eqref{eq:sectors} yields $\tr\eta H=\sum_S p_S\tr\omega_S H_S$. The maximum over each $\omega_S$ is $\lambda_{\max}(H_S)$ by the Rayleigh principle. The maximum over $p$ of $H(p)+\sum_S p_S a_S$ equals $\log\sum_S e^{a_S}$, where $a_S=(n-|S|)\log2+\lambda_{\max}(H_S)$. This is the classical Gibbs variational formula, whose optimizer is $p_S=e^{a_S}/\sum_Te^{a_T}$. All these operations are suprema; there is no minimax interchange. We obtain
\[
 q_n
 =\sup_H\log\frac{\sum_S2^{n-|S|}\exp(\lambda_{\max}(H_S))}{\tr e^H}
 \leq n\log\ph
\]
by Lemma~\ref{lem:trace}.

Finally consider the one-use state $\rho_*$ in Theorem~\ref{thm:main}. The receiver eigenvalues are $((1-u)/2,(1-u)/2,u)$ and the environment eigenvalues are $((1+u)/2,(1-u)/2)$. Because $(1-u)/2=u/\ph$ and $(1+u)/2=\ph u$, the terms in $\log u$ cancel in the entropy difference; the coefficient of $\log\ph$ is $\ph u+u/\ph=1$. Thus $\rho_*$ attains $\log\ph$, and tensor-product additivity of entropy gives $n\log\ph$ for $\rho_*^{\otimes n}$. This proves Theorem~\ref{thm:main}. Dividing by $n\log2$ gives the Zoo's regularized expression and, by the quantum channel coding theorem \cite{devetak}, the unassisted operational capacity.

\section*{Verification and disclosure}
This draft records a written argument. It has received an independent AI mathematical check, not external peer review. Lean currently checks the binary entropy bound, the Gibbs variational identities, the balanced one-qubit loss and several scalar steps; the all-input, all-use theorem has not yet been checked end to end. AI assistance contributed to proof development, formalization, review and drafting. The formalization status stated here is distinct from the scope of the written proof.


\clearpage
\begin{thebibliography}{10}
\raggedright

\bibitem{platypus}
F.~Leditzky, D.~Leung, V.~Siddhu, G.~Smith and J.~A.~Smolin.
\newblock The platypus of the quantum channel zoo.
\newblock \emph{IEEE Trans. Inform. Theory} \textbf{69}(6), 3825--3849 (2023).
\newblock \href{https://doi.org/10.1109/TIT.2023.3245985}{doi:10.1109/TIT.2023.3245985}; \href{https://arxiv.org/abs/2202.08380v2}{arXiv:2202.08380v2}.

\bibitem{zoo}
QIQCOP Zoo.
\newblock Quantum capacity of the symmetric platypus channel.
\newblock Problem \href{https://qiqc-op.com/problem/op_dfb4aa012543d43a/}{\texttt{op\_dfb4aa012543d43a}}, accessed 12 December 2026.

\bibitem{alhejji}
M.~A.~Alhejji and E.~Knill.
\newblock Towards a resolution of the spin alignment problem.
\newblock \emph{Commun. Math. Phys.} \textbf{405}, 119 (2024).
\newblock \href{https://doi.org/10.1007/s00220-024-04980-1}{doi:10.1007/s00220-024-04980-1}.

\bibitem{song}
Z.~Song and L.~Chen.
\newblock A counterexample to the strong spin alignment conjecture.
\newblock \emph{J. Math. Phys.} \textbf{67}, 112202 (2026).
\newblock \href{https://doi.org/10.1063/5.0347174}{doi:10.1063/5.0347174}.

\bibitem{smithwu}
G.~Smith and P.~Wu.
\newblock Additivity of quantum capacities in simple non-degradable quantum channels.
\newblock \emph{IEEE Trans. Inform. Theory} \textbf{71}(8), 6134--6154 (2025).
\newblock \href{https://doi.org/10.1109/TIT.2025.3583936}{doi:10.1109/TIT.2025.3583936}.

\bibitem{frenkel}
P.~E.~Frenkel.
\newblock Integral formula for quantum relative entropy implies data processing inequality.
\newblock \emph{Quantum} \textbf{7}, 1102 (2023).
\newblock \href{https://doi.org/10.22331/q-2023-09-07-1102}{doi:10.22331/q-2023-09-07-1102}; \href{https://arxiv.org/abs/2208.12194v4}{arXiv:2208.12194v4}.

\bibitem{hirche}
C.~Hirche and M.~Tomamichel.
\newblock Quantum R\'enyi and $f$-divergences from integral representations.
\newblock \emph{Commun. Math. Phys.} \textbf{405}, 208 (2024).
\newblock \href{https://arxiv.org/abs/2306.12343v3}{arXiv:2306.12343v3}.

\bibitem{muller}
A.~M\"uller-Hermes and D.~Reeb.
\newblock Monotonicity of the quantum relative entropy under positive maps.
\newblock \emph{Ann. Henri Poincar\'e} \textbf{18}, 1777--1788 (2017).
\newblock \href{https://doi.org/10.1007/s00023-017-0550-9}{doi:10.1007/s00023-017-0550-9}.

\bibitem{beigi}
S.~Beigi and H.~Mehrabi.
\newblock From qubit tensorization to Gaussian optimizers in bosonic systems.
\newblock \href{https://arxiv.org/abs/2610.28902}{arXiv:2610.28902} (2026).

\bibitem{devetak}
I.~Devetak.
\newblock The private classical capacity and quantum capacity of a quantum channel.
\newblock \emph{IEEE Trans. Inform. Theory} \textbf{51}(1), 44--55 (2005).
\newblock \href{https://arxiv.org/abs/quant-ph/0304127v6}{arXiv:quant-ph/0304127v6}.

\end{thebibliography}
\end{document}